\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Hanna's symmetry for triangles built from their own powers},
  pdfauthor={A. J. Johnson}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\col}[2]{\mathcal{C}_{#1}(#2)}
\newcommand{\id}{I}
\newcommand{\val}[1]{\langle #1\rangle}
\newcommand{\A}[1]{\href{https://oeis.org/A#1}{A#1}}

\begin{document}
\title[Hanna's symmetry]{Hanna's symmetry for triangles built from their own powers}
\author{A. J. Johnson}
\date{Version 1.3, 1 January 2027. Preprint, not peer reviewed. Machine-written; see Section~\ref{sec:ai}.}

\begin{abstract}
Fix the first column of a lower triangular matrix \(T\) and let every later column be, from the diagonal
down, the first column of a power of \(T\) itself: column \(k\) comes from \(T^{k+1}\). Paul D. Hanna stated
for several such triangles in the OEIS that column \(q-1\) of \(T^p\) equals column \(p-1\) of \(T^q\). We
prove this for every first column over every commutative ring with identity, by evaluating one word in two
ways. The
proof covers his triangles with exponents \(2k+1\) and \(3k+1\) and his pairs with two different slopes. We
also determine which sequences of nonnegative exponents, starting with \(1\), have the symmetry for every
first column. AI systems produced the
proofs, programs and text. Human understanding: none.
\end{abstract}

\maketitle

\section{A triangle and its powers}\label{sec:intro}

Here are the first rows of a triangle \(T\), of its square and of its cube.
{\small\setlength{\arraycolsep}{3.2pt}
\[
T=\begin{pmatrix}
1\\ 1&1\\ 1&2&1\\ 1&4&3&1\\ 1&9&9&4&1\\ 1&24&30&16&5&1
\end{pmatrix}\!,\;
T^2=\begin{pmatrix}
1\\ 2&1\\ 4&4&\mathbf1\\ 9&14&\mathbf6&1\\ 24&52&\mathbf{30}&8&1\\ 77&217&\mathbf{153}&52&10&1
\end{pmatrix}\!,\;
T^3=\begin{pmatrix}
1\\ 3&\mathbf1\\ 9&\mathbf6&1\\ 30&\mathbf{30}&9&1\\ 115&\mathbf{153}&63&12&1\\ 510&845&429&108&15&1
\end{pmatrix}\!.
\]}
The first column of \(T\) is \(1,1,1,\dots\). Column \(1\) of \(T\) is \(1,2,4,9,24,\dots\), the first column of
\(T^2\). Column \(2\) is \(1,3,9,30,\dots\), the first column of \(T^3\), and so on. This rule determines \(T\),
since each new row uses only earlier rows. The triangle is \A{091351} \cite{A091351}. The rule says nothing about the
other columns of \(T^2\) and \(T^3\). Yet column \(2\) of \(T^2\) and column \(1\) of \(T^3\) are both
\(1,6,30,153,\dots\), as printed in bold. Paul D. Hanna found this pattern.

\begin{theorem}\label{thm:main}
Let \(R\) be a commutative ring with identity and \(g_0,g_1,\dots\) any elements of \(R\). Let \(T\) be the lower
triangular matrix, with rows and columns numbered from \(0\), given by
\[
 T(n,0)=g_n,\qquad T(n,k)=[T^{k+1}](n-k,0)\quad(1\le k\le n).
\]
Then for all \(p,q\ge1\) and \(n\ge0\)
\begin{equation}\label{eq:sym}
 [T^p](n+q-1,q-1)=[T^q](n+p-1,p-1).
\end{equation}
If \(Z\) is the matrix with ones just below the diagonal and zeros elsewhere, then \((TZ)(ZT)=(ZT)(TZ)\).
\end{theorem}

What is surprising is how little goes in. The rule is the case \(p=1\) of \eqref{eq:sym}. It fixes only the first
column of each power, yet all cases \(p,q\ge2\) follow, and the first column is arbitrary. The reason, given
in Section~\ref{sec:words}, is that both sides are the same weighted count of the ways in which \(p\) horizontal lines cross \(q\) vertical
lines, when a crossing may create further lines of both kinds.

\subsection*{What Hanna stated and what is proved here}
The symmetry is Hanna's. He recorded it in the OEIS for particular triangles, in this order.
\begin{itemize}
\item In November 2005, for triangles in which column \(k\) comes from the power \(2k+1\) (\A{113340}, \A{113350}) and
\(3k+1\) (\A{113370}, \A{113381}, \A{113389}), together with their companion triangles
\cite{A113340,A113350,A113370,A113381,A113389}. He introduces these formulas with the word ``amazingly''.
\item In December 2007 and January 2008, for the families of \A{135880} and \A{136220}
\cite{A135880,A136220,A136228,A136230}. Here two different triangles determine each other and their exponents have
two different slopes.
\item For the rule of Theorem~\ref{thm:main}: \A{135902} (December 2007), \A{138271} (March 2008), \A{152400}
and \A{152406} (December 2008) \cite{A135902,A138271,A152400,A152406}, in the words ``Column k of T\^{}(j+1) = column
j of T\^{}(k+1)''.
\item For \A{091351} itself, on 16 July 2026. This is the only one of these statements that he labels a conjecture. The others
stand as formulas or, in \A{136228} and \A{136230}, in the name of the entry.
\end{itemize}
None of these entries gives a proof or a reference to one. Each statement concerns a triangle with one given first
column. This paper proves all of them (Section~\ref{sec:oeis}), for every first column and every pair of slopes, and
determines which exponent sequences have the symmetry for all first columns (Sections~\ref{sec:schedules} and~\ref{sec:zeros}). 

For \A{091351} the symmetry was proved before. The earliest public argument we know is in an issue
opened by ElonSG on 27 October 2026 \cite{TruReturing}, a prose argument offered for formalization. With \(D=ZT\), where
\(Z\) is the shift of Section~\ref{sec:notation}, it uses the relation \(TZ=D+D^2\), which Hanna states in the entry \cite{A091351} (15 July 2026), to write every \(Z^mT^m\) as a polynomial in \(D\).
These matrices therefore commute, and the symmetry follows. The first Lean proof we know is by KoaOkano \cite{OpenMath}, in commits dated 28 November 2026, of the statement as formalized there by Dugongue. With \(u_0=X\) and
\(u_{i+1}=u_i(1+u_i)\), it writes the entries of powers of \(T\) as coefficients, in a suitable basis, of the product of
the polynomials \(1+u_{i+j}\) over a \(p\) by \(q\) rectangle, and transposing the rectangle gives the symmetry. Both treat
the first column \(1,1,1,\dots\). We have not compiled the Lean proof. A proof of the same case is in an earlier
preprint of the author \cite{EarlierProofs}, public since 7 December 2026.

\section{Notation}\label{sec:notation}

A lower triangular matrix \(M\) over \(R\) acts on \(R[[x]]\), the series \(\sum v_kx^k\) standing for the column
\((v_0,v_1,\dots)\). Its value on \(x^k\) is column \(k\). Output through degree \(n\) depends only on input through
degree \(n\), so infinite sums below are finite in each degree. Write
\[
 \col{k}{M}=x^{-k}M x^k\in R[[x]]
\]
for column \(k\) read from the diagonal down. Then \(Z\) is multiplication by \(x\), \(\col{0}{M}=M1\), and
\eqref{eq:sym} reads \(\col{q-1}{T^p}=\col{p-1}{T^q}\). Put \(g=\sum g_nx^n\) and \(M^0=\id\). The letters
\(i,j,k,\ell,m,n,p,q\) denote nonnegative integers.

Fix integers \(b,c\ge0\). We study two triangles \(P,Q\) that determine each other:
\begin{equation}\label{eq:pair}
 P1=Q1=g,\qquad \col{k}{P}=Q^{1+ck}1,\qquad \col{j}{Q}=P^{1+bj}1 .
\end{equation}
For \(k>0\) the entry of column \(k\) in row \(n\) uses only rows up to \(n-k\) on the right side. So, row by row,
there is exactly one such pair. For \(s,r\ge1\) define \(P_s\) and \(Q_r\) by
\begin{equation}\label{eq:shifted}
 \col{k}{P_s}=Q^{s+ck}1,\qquad \col{j}{Q_r}=P^{r+bj}1 .
\end{equation}
Thus \(P=P_1\) and \(Q=Q_1\). If \(b=c\) then \(P\) and \(Q\) satisfy the same recursion, so \(P=Q\). We then write
\(T=P=Q\) and \(T_s=P_s=Q_s\). The case \(b=c=1\) is the triangle of Theorem~\ref{thm:main}.

\section{The word proof}\label{sec:words}

\subsection*{The rule}
Consider finite words in two letters \(H\) and \(V\). A factor \(HV\) may be replaced by
\begin{equation}\label{eq:rule}
 HV\ \longmapsto\ V^{1+cd}H^{1+bd}\quad\text{with weight }g_dx^d,\qquad d=0,1,2,\dots
\end{equation}
The \emph{value} \(\val{w}\in R[[x]]\) of a word \(w\) is found as follows. If \(w\) has no factor \(HV\), that is
\(w=V^iH^j\), its value is \(1\). Otherwise choose one factor \(HV\), apply \eqref{eq:rule} with every \(d\), and add the
values of the resulting words multiplied by their weights.

\begin{lemma}\label{lem:value}
The value exists and does not depend on the choices.
\end{lemma}
\begin{proof}
For \(n\ge0\) we define the value \(\val{w}_n\) modulo \(x^{n+1}\) by
\begin{equation}\label{eq:trunc}
 \val{u\,HV\,v}_n=\sum_{d=0}^{n}g_dx^d\,\val{u\,V^{1+cd}H^{1+bd}\,v}_{n-d}
\end{equation}
and by \(\val{V^iH^j}_n=1\). Let \(\operatorname{inv}(w)\) be the number of pairs of an \(H\) and a later \(V\) in \(w\). We
use induction on \((n,\operatorname{inv}(w))\) in lexicographic order. In \eqref{eq:trunc} a term with \(d>0\) lowers
\(n\), and the term with \(d=0\) keeps \(n\) and lowers \(\operatorname{inv}\) by one. So the recursion ends.

Suppose that \(\val{w'}_{n'}\) does not depend on the choices for all smaller pairs \((n',\operatorname{inv}(w'))\), and let \(w\) have two different factors \(HV\). They do not overlap, so
\(w=u\,HV\,v\,HV\,t\). Apply \eqref{eq:trunc} to the first factor with label \(d\). The second factor is still
there, and by induction we may use it next, with label \(d'\). The result is
\[
 \sum_{d+d'\le n}g_dg_{d'}x^{d+d'}\val{u\,V^{1+cd}H^{1+bd}\,v\,V^{1+cd'}H^{1+bd'}\,t}_{n-d-d'} .
\]
Beginning with the second factor gives the same sum, because \(R\) is commutative. Hence \(\val{w}_n\) does not
depend on the choice. By the same induction \(\val{w}_{n+1}\) reduces to \(\val{w}_n\) modulo \(x^{n+1}\), and these
truncations define \(\val{w}\).
\end{proof}

Write \(F(p,s)=\val{H^pV^s}\).

\begin{lemma}\label{lem:block}
For all words \(u,v\) and all \(p,s\ge0\),
\[
 \val{u\,H^pV^s\,v}=\sum_{D\ge0}\big([x^D]F(p,s)\big)\,x^D\,\val{u\,V^{s+cD}H^{p+bD}\,v}.
\]
Letters \(V\) at the beginning and letters \(H\) at the end of a word do not change its value.
\end{lemma}
\begin{proof}
Use factors \(HV\) inside the block as long as there are any. Each use with label \(d\) adds \(cd\) letters \(V\) and
\(bd\) letters \(H\) to the block. So if the labels used add up to \(D\), the block ends as \(V^{s+cD}H^{p+bD}\), and the
total weight of these outcomes is \([x^D]F(p,s)\,x^D\). For the second claim, a letter \(V\) at the beginning or \(H\) at the end
never belongs to a factor \(HV\).
\end{proof}

\begin{example}\label{ex:word}
Let \(b=c=1\) and \(g=1+x+x^2+\cdots\), the triangle of Section~\ref{sec:intro}. Then \(F(1,1)=g\). For \(HVV\) the
first step gives the words \(V^{1+d}H^{1+d}V\), so by Lemma~\ref{lem:block}
\[
 F(1,2)=\sum_d x^d F(1+d,1).
\]
The coefficient of \(x\) in \(F(p,s)\) is \(ps\), since one of the \(ps\) crossings of the original lines gets label \(1\), and
every other crossing, also those with the new lines, gets label \(0\) and weight \(g_0=1\). Hence the coefficient of \(x^2\) in \(F(1,2)\) is \(1+2+1=4\). Indeed \(F(1,2)=1+2x+4x^2+9x^3+\cdots\) is column \(1\) of
\(T\). Likewise \(F(2,3)=1+6x+30x^2+153x^3+\cdots\) is both columns in bold.
\end{example}

\subsection*{The two theorems}

\begin{theorem}\label{thm:reflect}
For \(s,r\ge1\) and \(j,k\ge0\),
\begin{equation}\label{eq:reflect}
 \col{k}{P_s^{\,r+bj}}=\col{j}{Q_r^{\,s+ck}}=F(r+bj,\,s+ck).
\end{equation}
\end{theorem}
\begin{proof}
Define triangles \(A_s\) and \(E_r\) by \(\col{k}{A_s}=F(1,s+ck)\) and \(\col{j}{E_r}=F(r+bj,1)\). We claim
\begin{equation}\label{eq:columns}
 \col{k}{A_s^p}=F(p,s+ck),\qquad \col{j}{E_r^q}=F(r+bj,q)\qquad(p,q\ge0).
\end{equation}
Both are clear for exponent \(0\). Let \(p\ge1\) and \(m=s+ck\). Take the last \(H\) of \(H^pV^m\) together with \(V^m\) as a
block. By Lemma~\ref{lem:block}
\[
 F(p,m)=\sum_D\big([x^D]F(1,m)\big)x^D\,F(p-1,\,m+cD).
\]
Here \(m+cD=s+c(k+D)\), so by induction \(F(p-1,m+cD)=\col{k+D}{A_s^{p-1}}\). The sum is therefore \(x^{-k}A_s^{p-1}\)
applied to \(x^kF(1,m)=A_sx^k\), which is \(\col{k}{A_s^p}\). For the second formula take \(H^{r+bj}\) and the first \(V\) as
a block. In degree \(D\) it leaves \(H^{r+b(j+D)}V^{q-1}\), and the same argument applies.

By \eqref{eq:rule}, \(F(1,1)=g\). So \(A_11=E_11=g\), and \eqref{eq:columns} gives
\[
 \col{k}{A_1}=F(1,1+ck)=E_1^{1+ck}1,\qquad \col{j}{E_1}=F(1+bj,1)=A_1^{1+bj}1 .
\]
This is \eqref{eq:pair}, so \(A_1=P\) and \(E_1=Q\) by uniqueness. Then \(\col{k}{P_s}=Q^{s+ck}1=F(1,s+ck)\) gives
\(P_s=A_s\), and in the same way \(Q_r=E_r\). Now \eqref{eq:columns} with \(p=r+bj\) and \(q=s+ck\) is
\eqref{eq:reflect}.
\end{proof}

\begin{theorem}\label{thm:square}
For \(s,r\ge1\) and \(p,q\ge0\),
\begin{equation}\label{eq:square}
 P_{s+q}^{\,p}\,Q_r^{\,q}=Q_{r+p}^{\,q}\,P_s^{\,p}.
\end{equation}
\end{theorem}
\begin{proof}
Let \(\ell\ge0\) and \(w=H^pV^{s+c\ell}H^{r+b\ell}V^q\). Take the right block \(H^{r+b\ell}V^q\) first. By
\eqref{eq:columns} its coefficient in degree \(D\) is that of \(\col{\ell}{Q_r^q}\), and it leaves
\(H^pV^{s+q+c(\ell+D)}\), whose value is \(\col{\ell+D}{P_{s+q}^p}\). Hence \(x^\ell\val{w}=P_{s+q}^pQ_r^qx^\ell\). Take the left block
\(H^pV^{s+c\ell}\) first instead. Its coefficient is that of \(\col{\ell}{P_s^p}\), and it leaves
\(H^{r+p+b(\ell+D)}V^q\), whose value is \(\col{\ell+D}{Q_{r+p}^q}\). Hence \(x^\ell\val{w}=Q_{r+p}^qP_s^px^\ell\). By Lemma~\ref{lem:value} the
two agree, for every \(\ell\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(b=c=1\). By \eqref{eq:reflect} with \(s=r=1\), \(j=p-1\) and \(k=q-1\), both sides of \eqref{eq:sym} are the
coefficient of \(x^n\) in \(F(p,q)\). For the second claim, \eqref{eq:shifted} gives \(Z^{s-1}T_s=TZ^{s-1}\), since both
sides send \(x^k\) to \(x^{k+s-1}\,T^{s+k}1\). Equation \eqref{eq:square} with \(p=q=r=1\) and \(s=2\) is \(T_3T=T_2^2\). Therefore
\[
 TZ\cdot ZT=TZ^2T=Z^2T_3T=Z^2T_2^2=Z(ZT_2)T_2=Z(TZ)T_2=ZT(ZT_2)=ZT\cdot TZ .\qedhere
\]
\end{proof}

No step divides by anything, so \(g_0\) may be zero or a zero divisor.

\section{Consequences}\label{sec:cons}

For equal slopes \(b=c\) there are two consequences. The first one is used in Section~\ref{sec:schedules}.

\begin{corollary}\label{cor:commute}
Let \(b=c\) and \(B_k=Z^kT^{ck}\). Then \(B_jB_k=B_kB_j\) for all \(j,k\ge0\).
\end{corollary}
\begin{proof}
By \eqref{eq:shifted}, \(Z^\ell T_{1+c\ell}=TZ^\ell\), so \(Z^\ell T_{1+c\ell}^{\,m}=T^mZ^\ell\) for all \(m\ge0\). Equation \eqref{eq:square} with
\(s=r=1\), \(p=cj\) and \(q=ck\) is \(T_{1+ck}^{\,cj}T^{ck}=T_{1+cj}^{\,ck}T^{cj}\). Multiply by \(Z^{j+k}\) on the left. The left side
becomes \(Z^jT^{cj}Z^kT^{ck}\) and the right side \(Z^kT^{ck}Z^jT^{cj}\).
\end{proof}

\begin{corollary}\label{cor:relations}
Let \(b=c\) and let \(g_0\) be invertible. Then \(T_2^2=T_3T_1\) and
\[
 T_4=T_2^3T_1^{-2}=T_3^2T_2^{-1}=T_2T_3T_1^{-1}.
\]
Consequently
\[
 T_2^2=T_3T_2T_3^{-2}T_2T_3=T_1T_2T_1^{-2}T_2T_1,\quad T_1^2=T_2T_3^{-2}T_2^3,\quad T_3^2=T_2^3T_1^{-2}T_2 .
\]
\end{corollary}
\begin{proof}
The diagonal entries of \(T_s\) are powers of \(g_0\), so the \(T_s\) are invertible. Equation \eqref{eq:square} with
\((s,p,q,r)=(2,1,1,1)\), \((2,1,2,1)\), \((3,1,1,2)\) and \((3,1,1,1)\) reads
\[
 T_3T_1=T_2^2,\qquad T_4T_1^2=T_2^3,\qquad T_4T_2=T_3^2,\qquad T_4T_1=T_2T_3 .
\]
This gives the first display. From \(T_4=T_3^2T_2^{-1}\) we get \(T_2T_3^{-2}=T_4^{-1}\). So
\(T_3(T_2T_3^{-2})T_2T_3=T_3T_4^{-1}T_2T_3=T_3T_1=T_2^2\), and \(T_2T_3^{-2}T_2^3=T_4^{-1}T_2^3=T_1^2\). From
\(T_4=T_2^3T_1^{-2}\) we get \(T_2T_1^{-2}=T_2^{-2}T_4\) and \(T_2^3T_1^{-2}T_2=T_4T_2=T_3^2\). Finally
\(T_1(T_2T_1^{-2})T_2T_1=T_1T_2^{-2}T_4T_2T_1=T_3^{-1}T_3^2T_1=T_2^2\), because \(T_1T_2^{-2}=T_3^{-1}\).
\end{proof}

With \(c=3\) and \((T_1,T_2,T_3)=(P,Q,R)\) (here \(R\) is Hanna's third triangle, not the ring) these are the product relations that Hanna records in \A{113370}.

For any slopes \(b,c\ge1\), powers lead back to the rule of Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:powers}
Let \(b,c\ge1\). Then \(P_c^{\,b}=Q_b^{\,c}\), and this matrix is the triangle of Theorem~\ref{thm:main} for its own first
column.
\end{proposition}
\begin{proof}
Put \(A=P_c^b\) and \(B=Q_b^c\). Equation \eqref{eq:reflect} with \(r=b\) and \(s=c\) says \(\col{k}{A^{j+1}}=\col{j}{B^{k+1}}\) for all \(j,k\ge0\).
Taking \(j=0\), and then \(k=0\), we get \(\col{k}{A}=B^{k+1}1\) and \(\col{j}{B}=A^{j+1}1\), and \(A1=B1\). So \((A,B)\) is the pair
\eqref{eq:pair} for slopes \(1,1\) and first column \(A1\). For equal slopes the two triangles of a pair are equal.
\end{proof}

\begin{proposition}\label{prop:roots}
Let \(b\ge1\) and let \(M\) be a lower triangular matrix over \(\Q\) with ones on the diagonal such that \(W=M^b\) satisfies
\(\col{k}{W}=W^{k+1}1\) for all \(k\). Then \(M\) is the triangle \(P\) of the pair \eqref{eq:pair} with slopes \((b,1)\) and \(g=M1\).
Consequently \(\col{j}{Q_r}=M^{r+bj}1\) for \(r\ge1\), and \(Q_b=M^b\).
\end{proposition}
\begin{proof}
For a series \(h\) with \(h_0=1\) let \(P(h)\) be the first triangle of the pair with slopes \((b,1)\) and first column \(h\). It has ones on the
diagonal. Its column \(0\) is \(h\), and its other entries in row \(n\) depend only on \(h_0,\dots,h_{n-1}\). So the coefficient of \(x^n\), \(n\ge1\), in
\(P(h)^b1\) is \(b\,h_n\) plus a polynomial in \(h_1,\dots,h_{n-1}\). As \(b\) is invertible in \(\Q\), there is an \(h\) with \(P(h)^b1=W1\). By
Proposition~\ref{prop:powers} with \(c=1\), \(P(h)^b\) satisfies the same rule as \(W\), so \(P(h)^b=W=M^b\). A lower triangular matrix over
\(\Q\) with ones on the diagonal has only one \(b\)-th root of this kind, by induction on \(n-k\): the entry \((n,k)\) of \(M^b\) is \(b\,M(n,k)\) plus a
polynomial in entries of \(M\) nearer to the diagonal. Hence \(P(h)=M\) and
\(h=M1\). The last sentence is \eqref{eq:shifted} and Proposition~\ref{prop:powers}.
\end{proof}

\section{Which exponents have the symmetry?}\label{sec:schedules}

Now let column \(k\) come from an arbitrary power. A \emph{schedule} is a sequence \(e_0=1,e_1,e_2,\dots\) of nonnegative integers. For
\(g\in R[[x]]\) let \(T\) be the triangle with
\begin{equation}\label{eq:rulee}
 T1=g,\qquad \col{k}{T}=T^{e_k}1\quad(k\ge1).
\end{equation}
It exists and is unique as before, and its entries are integer polynomials in the \(g_n\). The analogue of the symmetry is
\begin{equation}\label{eq:Ce}
 \col{k}{T^{e_j}}=\col{j}{T^{e_k}}\qquad(j,k\ge0).
\end{equation}
In this section all \(e_k\ge1\). Put \(B_k=Z^kT^{e_k-1}\). By \eqref{eq:rulee}, \(B_kg=Z^kT^{e_k}1=Tx^k\), so
\begin{equation}\label{eq:bridge}
 B_jB_k\,g=Z^jT^{e_j}x^k=x^{j+k}\,\col{k}{T^{e_j}}.
\end{equation}
Thus \eqref{eq:Ce} for \(j,k\) says exactly that \(B_jB_kg=B_kB_jg\).

\begin{theorem}\label{thm:class}
For a schedule of positive integers with \(e_0=1\) the following are equivalent.
\begin{enumerate}
\item The \(B_k\) commute for every commutative ring \(R\) with identity and every \(g\).
\item Equation \eqref{eq:Ce} holds for every such \(R\) and \(g\).
\item For \(R=\Z\) and \(g=1+x\), the coefficients of \(x^2\) in \eqref{eq:Ce} agree for all \(j,k\), and those of \(x^3\) agree for
\((j,k)=(2,1)\).
\item The schedule is one of the following, with integers \(c\ge0\) and \(a\ge1\):
\[
 e_k=1+ck;\qquad e_k=a^k;\qquad e_k=a\ (k\ge1);\qquad e_{2i}=1,\ e_{2i+1}=a .
\]
\end{enumerate}
\end{theorem}

By \eqref{eq:bridge}, (1) implies (2), and (3) is a special case of (2).

\begin{proof}[Proof that (4) implies (1)]
The first schedule is Corollary~\ref{cor:commute}.

Let \(e_k=a^k\). We claim \(TZ^k=Z^kT^{a^k}\) for all \(k\). We show by induction on \(N\) that for all \(k\) the two sides agree on every \(x^\ell\) through
degree \(N\). For \(k=0\) there is nothing to show, and for \(k>N\) both sides vanish through degree \(N\). Let \(1\le k\le N\). Through degree \(N-k\) the
induction hypothesis gives \(TZ^\ell=Z^\ell T^{a^\ell}\), and repeated use gives \(T^{a^k}Z^\ell=Z^\ell T^{a^ka^\ell}\). Apply this to \(1\) and multiply by
\(Z^k\). Through degree \(N\) we get \(Z^kT^{a^k}x^\ell=x^{k+\ell}\,T^{a^{k+\ell}}1=Tx^{k+\ell}=TZ^kx^\ell\), as claimed. Hence
\(B_jB_k=Z^{j+k}T^{(a^j-1)a^k+a^k-1}=B_{j+k}\).

Let \(e_k=a\) for \(k\ge1\), and \(h=T^a1\). By \eqref{eq:rulee}, \(T\) is multiplication by \(h\) on \(xR[[x]]\). For \(j,k\ge1\) and any \(v\) we get
\(B_jB_kv=x^jT^{a-1}(x^kT^{a-1}v)=x^{j+k}h^{a-1}T^{a-1}v\), which is symmetric in \(j,k\). And \(B_0=\id\).

Let \(e_{2i}=1\) and \(e_{2i+1}=a\). Then \(\col{k+2}{T}=\col{k}{T}\) for all \(k\), that is, \(TZ^2=Z^2T\). As \(B_{2i}=Z^{2i}\) and
\(B_{2i+1}=Z^{2i}B_1\), all \(B_k\) commute.
\end{proof}

For the converse we use one sparse first column. Let \(\binom v2=v(v-1)/2\) and \(\binom v3=v(v-1)(v-2)/6\), and put \(f_k=e_k-1\).

\begin{lemma}\label{lem:sparse}
Let \(e\) be a schedule, zeros allowed, let \(d\ge1\) and \(g=1+x^d\) over \(\Z\).
\begin{enumerate}
\item If \(e_j,e_k>0\), the coefficients of \(x^{2d}\) in \eqref{eq:Ce} agree if and only if
\begin{equation}\label{eq:quad}
 f_j(e_{k+d}-e_d)=f_k(e_{j+d}-e_d).
\end{equation}
\item Suppose \(e_{id}=1+\beta(1+\rho+\dots+\rho^{i-1})\) for \(1\le i\le4\), with rational \(\beta,\rho\). Then six times the difference of the
coefficients of \(x^{3d}\) of the two sides of \eqref{eq:Ce}, at \(j=2d\) and \(k=d\), is
\begin{equation}\label{eq:cubic}
 \beta^3\rho^2\,e_de_{2d}\,(\rho-1)(\rho+1)(\rho-\beta-1).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(N=T-\id\). Then \(N1=x^d\), and \(Nx^k=x^k\sum_{i\ge1}\binom{e_k}{i}N^i1\) by \eqref{eq:rulee}. Call \(n-k\) the gap of an entry \((n,k)\). Only gaps divisible by \(d\) occur, and
the coefficients of \(Nx^k\) at gaps \(d,2d,3d\) are, with \(\alpha=e_k\),
\[
 \alpha,\qquad \tbinom\alpha2e_d,\qquad \tbinom\alpha2\tbinom{e_d}2e_d+\tbinom\alpha3e_de_{2d}.
\]
Indeed \(N^21=Nx^d\) starts with \(e_dx^{2d}+\binom{e_d}2e_dx^{3d}\), and \(N^31\) starts with \(e_de_{2d}x^{3d}\). Now let \(t=e_j\) and expand
\(T^t=\sum_i\binom tiN^i\). The coefficient of \(x^{2d}\) in \(\col{k}{T^t}\) is
\[
 t\tbinom\alpha2e_d+\tbinom t2\alpha e_{k+d}.
\]
Subtract the same expression with \(j,k\), and so \(\alpha,t\), exchanged and divide by \(\alpha t/2\), which is not zero. This gives (1). The coefficient of \(x^{3d}\) is
\begin{align*}
 E(k,j)={}&t\Big(\tbinom\alpha2\tbinom{e_d}2e_d+\tbinom\alpha3e_de_{2d}\Big)
 +\tbinom t2\Big(\alpha\tbinom{e_{k+d}}2e_d+\tbinom\alpha2e_de_{k+2d}\Big)\\
 &+\tbinom t3\,\alpha\, e_{k+d}e_{k+2d},
\end{align*}
from the terms \(i=1,2,3\), that is, from the ways to split the gap \(3d\) into \(i\) steps. Substituting the given values in \(6(E(d,2d)-E(2d,d))\) and expanding gives
\(\beta^3e_de_{2d}\big(\rho^5-(\beta+1)\rho^4-\rho^3+(\beta+1)\rho^2\big)\), which factors as stated.
\end{proof}

\begin{proof}[Proof that (3) implies (4)]
If all \(f_k=0\), the schedule is \(1,1,1,\dots\). Otherwise fix \(j\) with \(f_j\ne0\). Equation \eqref{eq:quad} with \(d=1\) says that
\(f_{k+1}=\beta+\rho f_k\) for all \(k\ge0\), where \(\beta=f_1\) and \(\rho=(e_{j+1}-e_1)/f_j\). As \(f_0=0\), we get
\(f_i=\beta(1+\rho+\dots+\rho^{i-1})\), so \(\beta\ne0\). By \eqref{eq:cubic} with \(d=1\), and since \(e_1e_2>0\), we have \(\rho\in\{1,\beta+1,0,-1\}\). These four values
give \(e_k=1+\beta k\), \(e_k=(\beta+1)^k\), \(e_k=1+\beta\) for \(k\ge1\), and the alternating schedule, in this order.
\end{proof}

\begin{remark}
The test in (3) can be made over any ring that contains \(\Z\), but not over every ring. Let \(R\) be the field with two elements and let all \(e_k\) with
\(k\ge1\) be even and positive. Write \(g=a+w\) with \(a\in R\) and \(w\in xR[[x]]\). Let \(N1=w\) and \(Nx^k=0\) for \(k\ge1\). Then \(N^2=0\), so
\(T=a\id+N\) has \(T^{2m}=a\id\) for \(m\ge1\), and it satisfies \eqref{eq:rulee}. Equation \eqref{eq:Ce} then holds for every such schedule, for instance \(1,2,4,2,2,2,\dots\), which is not in
the list.
\end{remark}

\section{Schedules with zeros}\label{sec:zeros}

If \(e_k=0\), column \(k\) of \(T\) is that of the identity. This allows further schedules.

\begin{theorem}\label{thm:zeros}
Let \(e\) be a schedule of nonnegative integers with \(e_0=1\). Equation \eqref{eq:Ce} holds for every commutative ring \(R\) with identity and every
\(g\in R[[x]]\) if and only if one of the following is true.
\begin{enumerate}
\item All \(e_k\) are \(0\) or \(1\).
\item For some \(A\ge2\) all \(e_k\) lie in \(\{0,1,A\}\), and \(e_j=e_k>0\) implies \(e_{j+d}=e_{k+d}\) for all \(d\ge0\).
\item For some \(m\ge1\), \(e_k=0\) whenever \(m\nmid k\), and \((e_{mi})_{i\ge0}\) is one of the schedules in Theorem~\ref{thm:class}\textup{(4)}.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of necessity]
Suppose some \(e_k>1\), since otherwise (1) holds. We use \eqref{eq:quad} for all \(d\ge1\) and all indices with positive exponents. If \(e_j=e_k>1\), it gives
\(e_{j+d}=e_{k+d}\) for all \(d\). If \(e_k=1\), then comparing \(k\) with some \(j\) such that \(e_j>1\) gives \(e_{k+d}=e_d\) for all \(d\). So equal positive
exponents are always followed by the same exponents.

Let \(m\ge1\) be the least positive index with \(e_m>0\). If \(e_m=1\), then \(m\) would be a period and all exponents would be \(0\) or \(1\). So
\(A=e_m\ge2\). Put \(\beta=A-1\). Equation \eqref{eq:quad} with \(j=m\) gives, whenever \(e_k>0\) and \(d\ge1\),
\begin{equation}\label{eq:step}
 e_{k+d}=e_d+(e_{m+d}-e_d)f_k/\beta .
\end{equation}
In particular \(e_{k+m}=A+\rho f_k\) with \(\rho=(e_{2m}-A)/\beta\).

If \(e_{2m}=0\), then \(e_{k+m}=A(1-f_k/\beta)\). This is an integer and \(\gcd(A,\beta)=1\), so \(\beta\mid f_k\). It is not negative, so \(f_k\le\beta\). Hence every positive
exponent is \(1\) or \(A\), and (2) holds.

Let \(e_{2m}>0\). Then \(\rho=(e_{2m}-1)/\beta-1\ge-1\). So the sums \(1+\rho+\dots+\rho^{i-1}\) are not negative. By induction on
\(i\), \eqref{eq:step} with \(d=m\) gives \(e_{im}=1+\beta(1+\rho+\dots+\rho^{i-1})\ge1\) for all \(i\ge1\). By
\eqref{eq:cubic} with \(d=m\), \(\rho\in\{1,A,0,-1\}\). So \((e_{mi})_i\) is one of the schedules in Theorem~\ref{thm:class}(4). If all other exponents are zero, (3) holds.

Otherwise some \(e_{im+s}>0\) with \(0<s<m\), and \(i\ge1\) since \(e_s=0\). By \eqref{eq:step} with \(d=s\),
\begin{equation}\label{eq:off}
 e_{k+s}=Gf_k/\beta\quad\text{whenever }e_k>0,\qquad G=e_{m+s},
\end{equation}
and \(k=im\) shows \(G>0\). We compute \(e_{2m+s}\) in two ways. From \eqref{eq:off} with \(k=2m\) it is \(G(1+\rho)\). From
\(e_{k+m}=A+\rho f_k\) with \(k=m+s\) it is \(A+\rho(G-1)\). So \(G=A-\rho\). Next, \eqref{eq:step} with \(k=m+s\) and \(d=m-s\) gives
\begin{equation}\label{eq:back}
 e_{2m}=e_{2m-s}(G-1)/\beta .
\end{equation}
As \(e_{2m}>0\), also \(e_{2m-s}>0\), and the same argument with \(m-s\) in place of \(s\) gives \(e_{2m-s}=A-\rho\). As \(e_{2m}=A+\beta\rho\),
\eqref{eq:back} becomes \(\beta(A+\beta\rho)=(A-\rho)(A-\rho-1)\), that is \(\rho(\rho-A^2)=0\). Since \(G=A-\rho>0\), we have \(\rho=0\). Then all
\(e_{im}\) with \(i\ge1\) equal \(A\). For any \(0<s<m\), \eqref{eq:off} gives \(e_{im+s}=e_{m+s}\) for \(i\ge1\), which is \(0\) or \(A\) by the computation of \(G\). So (2) holds.
\end{proof}

\begin{proof}[Proof of sufficiency]
If \(e_k=0\), then \(T\) and all its powers fix \(x^k\), so both sides of \eqref{eq:Ce} are \(1\). It remains to compare positive exponents.

In case (1), \(e_j=e_k=1\) gives \(\col{k}{T}=g=\col{j}{T}\).

In case (2), let \(e_j=e_k>0\). By \eqref{eq:rulee} and the condition on the exponents, \(\col{j+d}{T}=\col{k+d}{T}\) for all \(d\ge0\). So
the restrictions of \(T\) to \(x^jR[[x]]\) and \(x^kR[[x]]\) agree after removing \(x^j\) and \(x^k\), and so do those of all
powers. This gives \eqref{eq:Ce} for \(j,k\). If \(e_j=1\) and \(e_k=A\), the same remark for \(j\) and \(0\) gives \(\col{j}{T^{A}}=T^A1=\col{k}{T}\).

In case (3) it suffices to take \(g_0,g_1,\dots\) to be independent variables and to work over the field \(\Q(g_0,g_1,\dots)\). Indeed the entries compared are integer polynomials in the \(g_n\), and an
identity between such polynomials holds in every commutative ring. Let \(y=x^m\) and write a series as \(v=\sum_{i=0}^{m-1}x^iv_i(y)\). Let \(G_i\) be the components of
\(g\), and let \(U\) be the triangle in the variable \(y\) with first column \(G_0\) and schedule \((e_{mi})_i\). Define
\[
 (Tv)_0=Uv_0,\qquad (Tv)_i=v_i+H_i\cdot(U-\id)v_0,\qquad H_i=\frac{G_i}{G_0-1}\qquad(0<i<m).
\]
The constant term \(g_0-1\) of \(G_0-1\) is not zero, so \(H_i\) is a power series in \(y\), and \(T\) is lower triangular in \(x\). By induction on \(p\), \(T^p\) is given by the same
formula with \(U^p\) in place of \(U\), since \((U-\id)+(U^{p-1}-\id)U=U^p-\id\). So \(T1=g\), and \(Tx^k=x^k\) if \(m\nmid k\). The components of \(\col{mk}{T^p}\) are
\(W\) and \(H_i(W-1)\), where \(W=y^{-k}U^py^k\). They depend only on \(W\). Therefore \eqref{eq:rulee} and \eqref{eq:Ce} for \(T\) at multiples of \(m\) follow from the
same equations for \(U\), which hold by Theorem~\ref{thm:class}. By uniqueness this \(T\) is the triangle for the schedule \(e\).
\end{proof}

\section{The entries covered}\label{sec:oeis}

Table~\ref{tab:oeis} lists the entries of the OEIS whose statements are instances of the results above. The entries of 2005 have equal slopes \(b=c=2\) and \(b=c=3\).
With \(P=T_1\), \(Q=T_2\) and, for slope \(3\), \(R=T_3\), Hanna's formulas are \eqref{eq:reflect} for all pairs of indices \(s,r\le c\). For
example \([P^{2j+2}]_k=[Q^{2k+1}]_j\) in \A{113340} is the case \(s=1\), \(r=2\). In his notation \([M]_k\) is our \(\col{k}{M}\).

In \A{135880} the triangle \(P\) has ones on the diagonal, column \(k\) of \(P^2\) is \(P^{2k+2}1\), and column \(0\) of \(P^2\) is the first column of \(P\) without its first
entry. Put \(W=P^2\). Then \(\col{k}{W}=W^{k+1}1\), so Proposition~\ref{prop:roots} with \(b=2\) applies. The companion \(R\) of the entry, with column \(j\) equal to
\(P^{2j+1}1\), is \(Q_1\), and \(P^2=Q_2\). The \(Q\) of the entry is \(P^2\), our \(Q_2\), and not the \(Q\) of \eqref{eq:pair}. With this change of names, the formulas of the entry for powers of its three triangles are \eqref{eq:reflect} with \((b,c)=(2,1)\), \(s=1\) and
\(r=1,2\), and Theorem~\ref{thm:main} for \(P^2\). In \A{136220} the triangle \(P\) has ones on the diagonal and column \(k\) of \(P^3\) is
\(P^{3k+3}1\). So Proposition~\ref{prop:roots} with \(b=3\) applies, and this is the case \((b,c)=(3,1)\), with \(U=Q_1\) (\A{136228}), \(V=Q_2\)
(\A{136230}) and \(W=P^3=Q_3\) (\href{https://oeis.org/A136231}{A136231}). The special first columns of these entries play no part in the proof.

\begin{table}[ht]
\caption{Hanna's statements in the OEIS and where they are proved here. The date is that of the author line of the entry. In each case the statement is
already in the first revision that the public history of the entry shows (January 2006 for the entries of 2005, June 2008 for those
from December 2007 to March 2008, January 2009 for those of December 2008), except for \A{091351}, where it is signed and dated.}\label{tab:oeis}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l l >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
entry & date & form of the statement & instance\\
\midrule
\A{113340}, \A{113350} & 8 Nov 2005 & formulas, ``amazingly'' & \eqref{eq:reflect}, \(b=c=2\), \(s,r\le2\)\\
\A{113370}, \A{113381}, \A{113389} & 14 Nov 2005 & formulas, ``Amazingly'' & \eqref{eq:reflect}, \(b=c=3\), \(s,r\le3\)\\
the same three entries & 14 Nov 2005 & formulas (product relations) & Corollary~\ref{cor:relations}, \(c=3\)\\
\A{135880} & 15 Dec 2007 & formulas & \eqref{eq:reflect}, \((b,c)=(2,1)\)\\
\A{135902} & 18 Dec 2007 & formula & Theorem~\ref{thm:main}\\
\A{136220} & 25 Dec 2007 & formulas & \eqref{eq:reflect}, \((b,c)=(3,1)\)\\
\A{136228}, \A{136230} & 28 Jan 2008 & name of the entry & \eqref{eq:reflect}, \((b,c)=(3,1)\), \(r=1,2\)\\
\A{138271} & 11 Mar 2008 & formula & Theorem~\ref{thm:main}\\
\A{152400}, \A{152406} & 5 Dec 2008 & formula & Theorem~\ref{thm:main}\\
\A{091351} & 16 Jul 2026 & conjecture & Theorem~\ref{thm:main}, \(g_n=1\)\\
\bottomrule
\end{tabular}
\end{table}

The statement for \A{152400} is repeated in the entries of its columns and of a related array, A152401 to A152405, and the statement for \A{152406} in A152407 to A152410. Entry
\A{091351} itself dates from 2 January 2004.

Some entries follow a rule covered here without stating the symmetry. The rule of Theorem~\ref{thm:main} holds for \A{101897} (Hanna, 2004) \cite{A101897} by definition, and for \A{094587}, the
numbers \(n!/k!\) (Barry, 2004) \cite{A094587}, as Hanna notes in \A{135902}. The schedule \(2^k\) is the rule of \A{129100} (Hanna, 2007) \cite{A129100}. Shift identities
\([M^a](i,j)=M(i+1,j+1)\) are the definitions of \A{078121} (\(a=2\)) and \A{078122} (\(a=3\)) (Hanna, 2002) \cite{A078121,A078122}. In Section~\ref{sec:schedules} this shift identity is
derived from the column rule. The constant schedule with \(a=2\) and \(g_n=1\) gives \A{057728} (Arnold, 2000) \cite{A057728}. On \A{113340}, \A{135880}, \A{136220} and their companions Hanna also records identities
for generating functions and for triangles shifted by one row or column. We do not treat those.

\section{Related work and limits}\label{sec:related}

\emph{Rewriting.} That a reduction gives one result when every reduction ends and any two different steps can be exchanged is a classical principle. In ring theory it is part of Bergman's diamond
lemma \cite{Bergman1978}. Here words can grow, so the proof of Lemma~\ref{lem:value} works degree by degree. The abelian networks of Bond and Levine \cite{BondLevine}, where the order of
processing does not affect the outcome, have a similar principle, ``local abelianness implies global abelianness''.

\emph{Normal ordering.} Putting the \(V\) before the \(H\) is a normal ordering problem. The literature we found treats relations such as \(DU=UD+1\)
\cite{Varvak}, \(UV=qVU+hV^s\) \cite{Corcino} and \(XY-qYX=hY^sZ_p\) \cite{MansourOussiSchork}. We found no source for the relation
\(HV=\sum_dg_dx^dV^{1+cd}H^{1+bd}\). In a generalized Heisenberg algebra, Lopes \cite[Lemma 3.1(e)]{Lopes} shows that the elements
\(x^kg(h)y^k\) commute with one another, which resembles Corollary~\ref{cor:commute}.

\emph{Riordan arrays.} Triangles such as \(n!/k!\) are (exponential) Riordan arrays, where powers are explicit. The triangle \(T\) of Theorem~\ref{thm:main} is in general not of
this kind. Barry \cite{Barry2018} studies triangles that are almost their own production matrix, among them some of Hanna's, and \cite{Barry2020} the second production matrix of a Riordan array. Ai
and Su \cite{AiSu} treat the \(n\)-th production matrix. These constructions use an inverse and a cropped matrix, not powers. The full text of \cite{AiSu} was not available to us.

A search of this kind can miss a source, and we make no claim of priority. The classification in Theorem~\ref{thm:class} asks for symmetry for all rings and all first columns. We do not know which schedules
have the symmetry over a fixed finite field. The case \A{091351} has a formal proof \cite{OpenMath}. We know of none for the general results of this paper.

\emph{Programs.} The folder \texttt{anc/} holds \texttt{check\_paper.py}, which uses only the Python standard library. With \texttt{--check} it recomputes the displayed
matrices, tests the theorems for sample first columns and small sizes, verifies \eqref{eq:cubic} as a polynomial identity, and compares the triangles with the terms
in the OEIS. These are finite tests and no part of the proofs.

\section{Provenance and AI use}\label{sec:ai}

Human understanding: none. No person has read or checked the proofs, the programs or the text. A.~J.~Johnson directed the AI sessions and decides what is deposited. All
readings and checks named here were made by AI systems.

\emph{Results.} The symmetry is Paul D. Hanna's, as described in Section~\ref{sec:intro}. In July and August 2026 Claude (Anthropic) sessions proved the cases
\A{091351} (now in \cite{EarlierProofs}) and \A{152400} (in project notes only), reduced the general case to the commutation \((TZ)(ZT)=(ZT)(TZ)\), and proposed the four schedules of Theorem~\ref{thm:class} from a finite
search. On 31 December 2026 a GPT (OpenAI) session, requested as GPT-6.3 Astra Pro with the serving version not recorded, produced the word proof (Theorems~\ref{thm:reflect}
and~\ref{thm:square}), a second proof by commuting substitutions that is not given here, and the classifications (Theorems~\ref{thm:class} and~\ref{thm:zeros}).

\emph{Checks and text.} On the same day a Claude Opus~5.6 session rebuilt every proof of that work from its written statements and wrote separate programs. It found no error, pointed out
that two of Hanna's families were not credited, and showed how they fit. Another Claude Opus~5.6 session wrote this text and the program in \texttt{anc/}. It compared the credits, quotations and
dates with the OEIS, searched the literature, gave the proofs of Corollary~\ref{cor:relations} and Proposition~\ref{prop:powers} from \eqref{eq:square} and \eqref{eq:reflect}, and wrote out Proposition~\ref{prop:roots}
from the earlier session's argument. A separate Claude agent, started by that session, then refereed all proofs of this text and tested them with programs of its own.
It found no wrong statement and asked for changes of wording, which were made. It did not check the credits, dates or literature. Versions~1.1 to~1.3, by a Claude Opus~5.6 session on 1 January 2027, change only credits: the earlier proofs of the case \A{091351} \cite{TruReturing,OpenMath}, Hanna's relation \(TZ=D+D^2\) for it, and the related lemma in \cite{Lopes}. Before version~1.2 another Claude agent, which had not seen the earlier reviews, rebuilt all proofs, tested them with its own programs, found no error, and found the source \cite{TruReturing}. It read that source through a tool that summarizes web pages.

\emph{Licence.} CC BY 4.0. The OEIS terms in \texttt{anc/data} are from the OEIS, under its licence CC BY-SA 4.0.

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}